\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Lip}{Lip}
\title[Quartic exponential matching]{Quartic exponential matching in the unit square}
\author{Will Howe}
\email{howew@purdue.edu}
\author{Grant Huffman}
\email{huffma97@purdue.edu}
\author{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author{Liam Kruer}
\email{kruerl@purdue.edu}
\thanks{The mathematical draft and exposition were developed and written with OpenAI Codex under the direction of the named contributors. Substantial portions of the argument and text are AI-generated.}
\date{November 9, 2026}

\begin{document}
\begin{abstract}
Take two independent samples of $n$ uniform points in the unit square.
We prove that, with probability at least one half, the points can be
paired so that the average of the exponential of the fourth power of
the normalized pair distance is at most two. The distance normalization
is $L\sqrt{\log n/n}$, with $L$ an absolute constant. One pairing
therefore satisfies both coordinate inequalities in the symmetric
$(4,4)$ case of Talagrand's matching problem. The argument first controls
a vector field transporting smoothed point densities, and then converts
that control to a pairing. The main estimate comes from a Gaussian
construction whose successive partitions depend only on noise already
revealed; a correction using the classical bottleneck matching preserves
the required density balance.
\end{abstract}
\maketitle

\section{Statement and notation}

Imagine $n$ red points and $n$ blue points, sampled independently and
uniformly in the unit square. A matching pairs every red point with one
blue point, using each blue point exactly once. We seek a matching in
which long pairs are rare, with a bound that controls the horizontal
and vertical errors at the same time.

Put $Q=[0,1]^2$, and write $|\cdot|$ for the Euclidean norm. All logarithms
are natural. A permutation $\pi$ specifies the pairing of the red point
$X_i$ with the blue point $Y_{\pi(i)}$. Talagrand's symmetric $(4,4)$
question \cite{TalagrandMatching} asks for one permutation satisfying
the two inequalities \eqref{eq:coordinate}, one for each coordinate.
We prove the Euclidean-distance bound \eqref{eq:main}; each coordinate
difference is at most that distance, so it gives the requested
simultaneous control.

\begin{theorem}\label{thm:main}
There is an absolute constant $L>0$ such that the following holds for every
integer $n\ge2$.  Let $X_1,\ldots,X_n,Y_1,\ldots,Y_n$ be independent,
uniformly distributed points of $Q$.  With probability at least $1/2$
there is a permutation $\pi$ of $\{1,\ldots,n\}$ such that
\begin{equation}\label{eq:main}
 \frac1n\sum_{i=1}^n
 \exp\left(\frac{|X_i-Y_{\pi(i)}|^4}{L^4 a_n^4}\right)\le2,
 \qquad a_n=\sqrt{\frac{\log n}{n}}.
\end{equation}
Consequently the same permutation satisfies, for $j=1,2$,
\begin{equation}\label{eq:coordinate}
 \sum_{i=1}^n
 \exp\left(\left(\sqrt{\frac n{\log n}}
          \frac{|X_i^j-Y_{\pi(i)}^j|}{L}\right)^4\right)\le2n.
\end{equation}
\end{theorem}

\subsection*{What the estimate says}
Write $d_i=|X_i-Y_{\pi(i)}|$ for the lengths of the matched pairs.
Inequality \eqref{eq:main} immediately gives, for every $t\ge0$,
\[
 \frac1n\#\{i:d_i>La_nt\}\le 2e^{-t^4}.
\]
It also gives both
\[
 \frac1n\sum_i d_i\le La_n(\log 2)^{1/4},\qquad
 \max_i d_i\le La_n(\log(2n))^{1/4}.
\]
The first follows from Jensen's inequality, and the second by bounding
each summand in \eqref{eq:main} by $2n$. Thus the same matching has small
average distance, a controlled largest distance, and an explicit bound
on the fraction of pairs at every intervening scale.

The Leighton--Shor theorem supplies the largest-distance bound at this
order, while the AKT theorem supplies the average-distance bound; see
\cite{TalagrandMatching} and \cite[Theorem 4.7.1]{TalagrandBook}.
The additional task here is to obtain the fourth-power exponential
estimate for one matching. We treat only the symmetric $(4,4)$ case.

\subsection*{How the proof is organized}
The argument has four stages. The purpose of the continuous and Gaussian
constructions is to build a pairing of the original finite point sets.

\begin{enumerate}[leftmargin=*,itemsep=4pt]
\item \emph{Replace the points by densities and reduce matching to a
flow estimate.} Spread each point over a neighborhood of radius
$h\asymp a_n$. With high probability the two resulting densities
$\rho_{X,h}$ and $\rho_{Y,h}$ are bounded above and below. A vector field
$J$ with $\operatorname{div}J=\rho_{X,h}-\rho_{Y,h}$ and zero normal
component at the boundary describes how to move the excess of the
first density to fill the deficit of the second. Lemma~\ref{lem:transport}
shows that a fourth-power exponential bound on $J/a_n$ gives the
desired bound on the pair lengths. Its proof follows the flow, obtains
a fractional matching, and chooses one permutation from a convex
decomposition of that matching.

\item \emph{Control a Gaussian model of the density imbalance.}
The main construction reveals noise one scale at a time. Before the
next independent noise is revealed, it chooses the shapes of the next
cells using the field already built. This is the meaning of
``predictable'' in Section~4. The area-preserving matrix in
\eqref{eq:Az} contracts in the direction of the existing vector and
expands in the perpendicular direction. Its identity $|A(z)z|\le1$
controls fluctuations of the squared length even when the vector is
large. Section~5 turns this control into an $e^{-ct^4}$ tail up to a
cutoff $R=(\log(2/h))^{1/4}$. The exact Gaussian law of the resulting
source is checked in Lemma~\ref{lem:white}.

\item \emph{Pass from Gaussian noise to the actual samples.}
The coupling in Section~7 compares the smoothed empirical imbalance
with the Gaussian source. Their difference is the divergence of a
field whose supremum is $O(a_n)$, which can be absorbed at the desired
scale. The result of the Gaussian construction is therefore useful for
the sampled points themselves.

\item \emph{Repair large field values without changing the imbalance.}
The stopped estimate does not yet give a full exponential moment at
all field values. Section~8 uses the classical bottleneck matching to
produce a second field with the same divergence and a uniform bound.
The difference of the two fields is divergence-free, so it is represented
by a stream function. Truncating that function repairs the exceptional
large values while retaining the required divergence. Lemma~\ref{lem:splice}
gives the full exponential bound, and Lemma~\ref{lem:transport} then
returns a matching of the original points.
\end{enumerate}

The last section assembles these statements and accounts for their
exceptional events. We prove the probability threshold $1/2$ in the
question; we do not use a stronger probability assertion as an input.

Constants denoted by $c,C$ are positive and absolute, and may change from
line to line.  When a fixed failure probability is prescribed, they may
also depend on that probability.  An isonormal process on a real Hilbert
space $H$ is a centered Gaussian linear map $W:H\to L^2(\Omega)$ with
$\E W(f)W(g)=\langle f,g\rangle$.  White noise on $Q$ means the isonormal
process on $L^2(Q)$.  Its mean-zero part is $f\mapsto W(f-\int_Q f)$.
Boundary flux identities are interpreted distributionally after extension
by zero; thus no boundary measure is present.

\section{Compact smoothing and transport}

Let $T=(\R/2\Z)^2$ with its ordinary area measure.  A scalar field on $Q$
is extended evenly in both coordinates to $T$; a vector field is extended
so that its normal component is odd and its tangential component even at
each side.  Choose a nonnegative smooth function $\eta$ of integral one,
even in each coordinate, supported in $[-2,2]^2$, and bounded below by a
positive constant on $[-1,1]^2$.  For $0<h<1/4$ let $\eta_h$ be its
periodization at scale $h$.  Define
\begin{equation}\label{eq:kh}
 k_h(x,z)=\sum_{g\in\{\pm1\}^2}\eta_h(x-gz),\qquad x,z\in Q.
\end{equation}
Each of the integrals of this kernel in one variable is one.  Moreover
$k_h(x,z)>0$ implies $|x-z|\le2\sqrt2h$.  Indeed the circle distance
between $x_j$ and $\pm z_j$ is at least $|x_j-z_j|$ for
$x_j,z_j\in[0,1]$.

For a sample $U=(U_i)_{i\le n}$ put
$\rho_{U,h}(x)=n^{-1}\sum_i k_h(x,U_i)$.  Choose a sufficiently large
fixed $A$, and set
\begin{equation}\label{eq:mesh}
 m=\lfloor (A a_n)^{-1}\rfloor,\qquad h=m^{-1}.
\end{equation}
We first take $n$ large enough that $m\ge4$.  Then $Aa_n\le h\le2Aa_n$.
The finitely many other values of $n$ will be handled at the end.

\begin{lemma}\label{lem:density}
With probability $1-o(1)$ both $\rho_{X,h}$ and $\rho_{Y,h}$ lie between
fixed positive constants $c_0,C_0$ on $Q$.  On the same event, smoothing
either sample at any radius $s\ge h$, with $s<1/4$, gives a density at most
an absolute constant.
\end{lemma}
\begin{proof}
Partition $Q$ into the $m^2$ squares of side $h$.  Each count has binomial
law with mean $nh^2$.  The exponential Markov inequality for a binomial
variable gives
\[
 \Prob\{N_C\notin[nh^2/2,2nh^2]\}\le2e^{-cnh^2}.
\]
A union bound over both samples is at most $4m^2e^{-cnh^2}=o(1)$ when
$A$ is sufficiently large.  A point's own cell gives the lower density
bound using the lower bound on $\eta$, and a bounded number of neighboring
cells give the upper bound.  At radius $s$, the support meets
$O((s/h)^2)$ cells and the kernel is $O(s^{-2})$, proving the last
assertion, including reflected cells.
\end{proof}

\begin{lemma}[Flux-to-matching reduction]\label{lem:transport}
Suppose $c_0\le\rho_{X,h},\rho_{Y,h}\le C_0$ and $J$ is a smooth field
on $Q$ with zero normal component and
$\diver J=\rho_{X,h}-\rho_{Y,h}$.  If
\begin{equation}\label{eq:quarticflux}
 \int_Q \exp\bigl((|J|/b)^4\bigr)\le D,
\end{equation}
then a permutation satisfies \eqref{eq:main} with $L a_n$ replaced by
$C\max(h,b)$, where $C$ depends only on $c_0,C_0,D$.
\end{lemma}
\begin{proof}
Set $\rho_t=(1-t)\rho_{X,h}+t\rho_{Y,h}$ and $v_t=J/\rho_t$.
The smooth vector field $v_t$ is tangent to the boundary and its flow
$T_t$ stays in $Q$.  The identity
$\partial_t\rho_t+\diver(\rho_t v_t)=0$, together with the Jacobian
formula for the flow, gives $(T_t)_\#(\rho_{X,h}\,dx)=\rho_t\,dx$.
For any convex nondecreasing $\Psi$ with $\Psi(0)=0$, Jensen's inequality
along trajectories gives
\begin{align*}
 \int_Q\Psi\bigl(c_0|T_1(z)-z|/b\bigr)\rho_{X,h}(z)\,dz
 &\le\int_0^1\int_Q\Psi\bigl(c_0|v_t(x)|/b\bigr)\rho_t(x)\,dx\,dt\\
 &\le C_0\int_Q\Psi(|J(x)|/b)\,dx.
\end{align*}
Choose a uniform label $i$, move $X_i$ to $z$ with density $k_h(z,X_i)$,
then to $w=T_1(z)$, and finally choose label $k$ with probability
$k_h(w,Y_k)/(n\rho_{Y,h}(w))$.  The last label is uniform because the
law of $w$ is $\rho_{Y,h}\,dw$.  Both smoothing moves have length at most
$2\sqrt2h$.  Applying convexity to these three displacements with
$\Psi(t)=e^{t^4}-1$ bounds the mean label-pair cost at scale
$C\max(h,b)$ by a constant depending only on the displayed parameters.

The matrix of label-pair probabilities, multiplied by $n$, is doubly
stochastic.  For completeness, it is a convex combination of permutation
matrices: the support of a doubly stochastic matrix satisfies Hall's
condition, since rows in a set of size $r$ have total mass $r$ and each
neighboring column has mass at most one.  Hall's matching criterion follows
by the usual augmenting-path argument: if a maximum matching leaves a row
unmatched, the rows reachable from it by alternating paths have fewer
neighbors than rows.  Thus a support permutation exists.  Subtract the
smallest entry on this permutation, normalize the remaining matrix, and
repeat; at each nonterminal step an additional positive entry vanishes.
This proves the decomposition in finitely many steps.

Some component has no greater total cost than the fractional plan.
Finally, if $n^{-1}\sum_i e^{t_i}\le D_1$, then
$n^{-1}\sum_i e^{t_i/q}\le D_1^{1/q}$ by concavity, for $q\ge1$.
Taking $q$ large enough makes the bound two and completes the proof.
\end{proof}

\section{A local Gaussian flux on affine Whitney cells}

Let $Q_0=(-1/2,1/2)^2$, and put $d(u)=\dist(u,\partial Q_0)$.
Fix a sufficiently small absolute $\eps>0$.  If $D$ is a real matrix
with determinant one and $q=\|D^{-1}\|$, take the maximal dyadic squares
$S$ in $DQ_0$ satisfying, on their closures,
\begin{equation}\label{eq:whitney}
 \ell(S)\le\eps q^{-1}\inf_{w\in S}d(D^{-1}w).
\end{equation}
Here $q\ge1$.  Half-open representatives partition $DQ_0$ up to a null
set, since every interior point off dyadic boundaries has arbitrarily
small eligible squares.  The function $d(D^{-1}w)$, extended by zero, is
$q$-Lipschitz.  If a square's parent is ineligible or meets the complement,
this Lipschitz bound and maximality imply
\begin{equation}\label{eq:whitneysize}
 c_\eps d(u)/q\le\ell(S)\le\eps d(u)/q,
 \qquad u\in C=D^{-1}S.
\end{equation}
The children $C$ are parallelograms.  One of $D^{-1}e_1,D^{-1}e_2$ has
length at least $q/\sqrt2$; choose its unit direction $e$.  All children
have an edge parallel to $e$, of length $l_C\asymp_\eps d(u)$ on $C$.
Their diameters, and the norms of their affine linear parts as images of
$Q_0$, are also comparable to $d(u)$.  By reducing $\eps$, all these
linear parts have norm at most a fixed $\rho<1$.  No lower bound on the
short edge is used.

Let $P$ be orthogonal projection in $L^2(Q_0)$ onto child-constant
functions, and $P_0$ projection onto constants.  Choose a nonnegative
smooth bump $b$ of integral one supported in a fixed central ball of $Q_0$.
The Bogovski\u\i\ kernel, in dimension two, is
\begin{equation}\label{eq:bogovskii}
 K(u,v)=(u-v)\int_1^\infty b(v+t(u-v))t\,dt.
\end{equation}
This is the classical integral construction; see
\cite{CostabelMcIntosh}.  The estimates needed here are proved below.

\begin{lemma}\label{lem:local}
There is an absolute constant $C$, independent of $D$, such that
\begin{align}
 \|(P-P_0)K(u,\cdot)\|_2&\le C,\label{eq:rowbound}\\
 \|(P-P_0)(K(u,\cdot)-K(u',\cdot))\|_2
 &\le C\min\{1,(|u-u'|/d_C)^{1/3}\}\label{eq:increment}
\end{align}
for $u,u'$ in the closure of the same child $C$, where
$d_C=d(c_C)$ and $c_C$ is its center.  Projections of the integrable
kernel mean its cell averages.  For isonormal $W$ define the two
components of $H(u)$ by applying $W$ to the two rows of
$(P-P_0)K(u,\cdot)$.  Then
\[
 \diver H=W\bigl((P-P_0)\,\cdot\bigr)
\]
with zero normal boundary condition.  On each child a continuous
modification satisfies, with $\gamma=1/6$,
\begin{equation}\label{eq:holdertail}
 \Prob\left\{sup_C|H|+d_C^\gamma[H]_{C^\gamma(C)}>t\right\}
 \le C e^{-ct^2},\qquad t\ge1.
\end{equation}
All statements remain valid conditionally if $D$ is determined before
the independent process $W$ is sampled.
\end{lemma}
\begin{proof}
Directly from \eqref{eq:bogovskii},
\begin{equation}\label{eq:kernelbounds}
 |K(u,v)|\le C|u-v|^{-1},\quad
 |\partial_uK(u,v)|\le C|u-v|^{-2},\quad
 K(u,v)=0\quad\hbox{if }|u-v|>C d(u).
\end{equation}
For the first two bounds the integration is restricted to
$t\le C/|u-v|$; differentiating $b$ gives one additional factor $t$.
For the third, if $z=v+t(u-v)$ is in the central ball, then
$u=(1-t^{-1})v+t^{-1}z$.  Signed distances to the four sides are affine
on this segment, so $d(u)\ge c/t$ while $|u-v|=|z-v|/t\le C/t$.

We claim, for $0<r\le c d(u)$,
\begin{equation}\label{eq:near}
 \left\|P\bigl(|K(u,\cdot)|\ind_{|u-\cdot|\le r}\bigr)\right\|_2^2
 \le C r/d(u).
\end{equation}
For a nonnegative function $k$, use cross-sections of a child along $e$.
Every such cross-section has length $l_C$.  If $I_C$ is the projection
onto $e^\perp$, Cauchy--Schwarz gives
\[
 \frac{(\int_C k)^2}{|C|}
 \le\frac1{l_C}\int_{I_C}
 \left(\int_{C\cap\{v_\perp=s\}}k\,d\ell\right)^2ds.
\]
For a child meeting the ball in \eqref{eq:near},
$l_C\ge c_\eps d(u)$.  At a fixed transverse coordinate its contributing
sections are disjoint intervals of at least this length, each meeting an
interval of length at most $2r$.  There are consequently only
$O_\eps(1)$ of them.  The first bound in \eqref{eq:kernelbounds} bounds
each line integral by
$C\log(2+r/|s-u_\perp|)$, and it vanishes when $|s-u_\perp|>r$.
The integral of the square of this logarithm is $O(r)$.  Sum over the
children to prove \eqref{eq:near}.  This also controls the signed vector
components.

Outside the ball of radius $c d(u)$, \eqref{eq:kernelbounds} gives a
bounded $L^2$ norm: the possible radii range between two constant
multiples of $d(u)$.  Projection contracts $L^2$.  The parent average is
the constant projection of the child average.  This proves
\eqref{eq:rowbound}, and the same argument bounds the projection of
the absolute kernel.

For \eqref{eq:increment} let $\delta=|u-u'|\ll d_C$ and take
$r=d_C(\delta/d_C)^{2/3}$.  Near the two points, \eqref{eq:near} gives an
$L^2$ bound $C(r/d_C)^{1/2}$.  Outside these balls the derivative bound
in \eqref{eq:kernelbounds}, integrated in $L^2$ along the segment, gives
$C\delta/r$.  These bounds agree at $C(\delta/d_C)^{1/3}$.  The remaining
values of $\delta$ are covered by \eqref{eq:rowbound}.

If $g\in L^2(Q_0)$ has mean zero, $Bg(u)=\int K(u,v)g(v)\,dv$ obeys
$\diver Bg=g$, including after extension by zero.  Indeed pairing with
$\nabla\varphi$ and using $z=v+t(u-v)$ gives
\[
 \int Bg\cdot\nabla\varphi
 =\int g(v)\int b(z)\int_0^1
       (z-v)\cdot\nabla\varphi(v+s(z-v))\,ds\,dz\,dv
 =-\int g\varphi.
\]
The term $\varphi(z)$ vanishes by the mean-zero condition.  Contributing
segments stay in $Q_0$, and the size bound makes the pairing absolutely
integrable.  Apply this identity to $(P-P_0)g$.  The row bounds and the
corresponding absolute-kernel bound justify interchanging $W$ and the
$u$-integral, or equivalently first using finite sums of cell averages and
then passing in $L^2$.  This proves the asserted divergence identity.

Finally cover a child by nets of mesh $2^{-j}d_C$ with $O(2^{2j})$
points, join points to a nearest point in the preceding net, and include
nearby same-level pairs.  By \eqref{eq:increment}, the probability that
any level-$j$ link exceeds $t2^{-j\gamma}$ is bounded by
\[
 C2^{4j}\exp\{-ct^2 2^{2j(1/3-\gamma)}\}.
\]
The sum over $j$ is $Ce^{-ct^2}$ for $t\ge1$.  Add a base value using
\eqref{eq:rowbound}; summing links gives the modification and the
H\"older seminorm bound.  Nets can be chosen from a fixed countable dense
set in square coordinates, so they are measurable in $D$.  Countably
many children can be treated simultaneously.  Values from different
children need not be identified on their boundaries.
\end{proof}

\section{Predictable partitions and exact white noise}

Fix $0<h<1/10$, and put
\begin{equation}\label{eq:KR}
 K_*=\log(2/h),\qquad R=K_*^{1/4}.
\end{equation}
For $z\in\R^2$ write $s_z=1+|z|^2$ and define
\begin{equation}\label{eq:Az}
 A(z)=\sqrt{s_z}\,I-\frac{zz^{\mathsf T}}{\sqrt{s_z}}.
\end{equation}
Its eigenvalues in the radial and tangential directions are respectively
$s_z^{-1/2}$ and $s_z^{1/2}$.  In particular
\begin{equation}\label{eq:Aproperties}
 \det A(z)=1,\qquad |A(z)z|\le1,\qquad
 \|A(z)\|=\sqrt{1+|z|^2}.
\end{equation}
Let $p_R$ denote Euclidean projection onto the radius-$R$ ball.  Every
metric state below is capped by using $A(p_R z)$.

Start with $Q$ as one cell, old matrix $I$, and field $Z_0=0$.
A current cell has the form $P=c+sA_{\rm old}Q_0$.  If
$\diam P\le h$, leave it unchanged thereafter.  Otherwise evaluate the
previous field at $c$, set $A_{\rm new}=A(p_R Z_{i-1}(c))$, and use
\eqref{eq:whitney} with $D=A_{\rm new}^{-1}A_{\rm old}$ in its old
coordinates.  Each child is
$C=c'+s\ell(S)A_{\rm new}Q_0$.  If $B_P=sA_{\rm old}$ and
$B_C=s\ell(S)A_{\rm new}$ are the affine linear parts, then
\begin{equation}\label{eq:contraction}
 \|B_P^{-1}B_C\|\le\rho<1.
\end{equation}
Thus every active branch has length at most
$N=\lceil C K_*\rceil$ for a fixed $C$; choose it so that
$\sqrt2\rho^N\le h$.  In particular every final cell has diameter at
most $h$.  This remains true with arbitrarily small Whitney children.

Let $P_i$ be projection onto constants on the partition after step $i$,
and $P_0$ onto global constants.  Use independent isonormal processes
$W_i$ on $L^2(Q)$, $1\le i\le N+1$.  The step-$i$ partition is chosen
before $W_i$ is used.  Expose the source
\[
 \xi_i(g)=W_i((P_i-P_{i-1})g).
\]
On each active parent use the field of Lemma~\ref{lem:local}.  The map
$g\mapsto s g(c+sA_{\rm old}\,\cdot)$ is the relevant $L^2$ isometry,
so the physical source is $s^{-1}$ times the normalized source.  Push
the normalized field $H$ forward as $A_{\rm old}H$; its physical
divergence is $s^{-1}\diver H$.  Add this physical flux, divided by
$\sqrt{K_*}$, to $Z_{i-1}$ to obtain $Z_i$.

The fields of previous steps are continuous on the interior of each
current parent.  Hence the center evaluations are defined.  At each step
all children have countable dyadic addresses.  Kernel rows are measurable
$L^2$ functions of their parameters, and their Gaussian pairings may be
constructed from fixed orthonormal-basis expansions.  The countable nets
in Lemma~\ref{lem:local} give measurable point evaluations.  These facts
give a joint measurable construction.  Since
$\|A_{\rm old}\|\le C R$, \eqref{eq:rowbound} gives finite
$L^2(\Omega\times Q)$ norm at each step; summing the zero-normal
identities over the parents produces no boundary term.

\begin{lemma}\label{lem:white}
Define
\[
 \xi_{\rm res}(g)=W_{N+1}((I-P_N)g),\qquad
 \xi=\sum_{i=1}^N\xi_i+\xi_{\rm res}.
\]
Then $\xi$ has exactly the law of mean-zero white noise on $Q$, and
\begin{equation}\label{eq:divZN}
 \diver(\sqrt{K_*}Z_N)=\xi-\xi_{\rm res}.
\end{equation}
Conditionally on the preceding construction the residual has the stated
independent isonormal representation.
\end{lemma}
\begin{proof}
For deterministic $g$, the increments are conditionally centered normal
variables with predictable variances
$v_i=\|(P_i-P_{i-1})g\|_2^2$ and final variance
$v_{N+1}=\|(I-P_N)g\|_2^2$.  Nested orthogonal projections give,
pathwise,
\[
 \sum_{i=1}^{N+1}v_i=\|(I-P_0)g\|_2^2.
\]
The conditional Gaussian formula makes
$\exp(i\sum_{i\le j}\xi_i(g)+\frac12\sum_{i\le j}v_i)$ a complex
martingale of initial mean one, including the residual as the last step.
Its modulus is bounded by $\exp(\|g\|_2^2/2)$, so the final
characteristic function is
$\exp(-\|(I-P_0)g\|_2^2/2)$.  Apply this to all real linear
combinations of any finite collection of test functions to obtain the
joint Gaussian law.  The divergence formula follows by summing the local
identities.  The last assertion follows directly from independence of
$W_{N+1}$.
\end{proof}

\section{The quartic stopped estimate}

In this section a uniform point $x\in Q$, independent of all the Gaussian
processes, is included in the initial information.  With probability one
it misses all cell boundaries.  All probabilities and expectations in
this section include this point.  Write $Z_i=Z_i(x)$.
For its child at active step $i$, let $G_i$ be the random H\"older bound
in \eqref{eq:holdertail}; set $G_i=0$ when inactive.  The child and its
matrix are known before the fresh noise is sampled.  Conditional iteration
of the exponential-square bound gives, after choosing a sufficiently
large fixed constant,
\begin{equation}\label{eq:Gsum}
 \Prob\left\{\sum_{i=1}^N G_i^2>C K_*\right\}\le Ce^{-cK_*}.
\end{equation}
The exponent in this estimate can be made any prescribed fixed multiple
of $K_*$ by enlarging $C$.

Stop the pointwise calculation at the first step with $|Z_i|>R$, retaining
that step.  Subsequent terms in the calculation are zero.  At an active
step let $\widehat z_i$ be the capped state used for its old metric.  For
$i\ge2$ it is the cap of $Z_{i-2}$ at the center of the preceding
parent; for $i=1$ it is zero.  Before the crossing put
$\delta_i=|Z_{i-1}-\widehat z_i|$, and put it zero at inactive or
subsequently stopped steps.  Both vectors in this difference lie in the
radius-$R$ ball, so $\delta_i\le2R$.

\begin{lemma}\label{lem:mismatch}
On the good event $\sum_{i=1}^N G_i^2\le C K_*$ from \eqref{eq:Gsum},
\begin{equation}\label{eq:deltasum}
 \sum_i\delta_i^2\le C R^2.
\end{equation}
\end{lemma}
\begin{proof}
Projection onto the cap ball cannot increase the distance from
$Z_{i-1}\in\overline B(0,R)$.  The last increment at $x$ has size at
most $C R G_{i-1}/\sqrt{K_*}$.  For an earlier increment $j\le i-2$,
both $x$ and the center used in step $i-1$ belong to the $j$th child.
In the $j$th parent's coordinates their distance is at most
\[
 C\|B_{P_{j-1}}^{-1}B_{P_j}\|\rho^{i-2-j}.
\]
The first factor is comparable to the $d_C$ of that child by
\eqref{eq:whitneysize}.  Apply \eqref{eq:holdertail} to the oscillation,
and use $\|A_{\rm old}\|\le C R$.  It follows that
\[
 \delta_i\le\frac{C R}{\sqrt{K_*}}
 \left(G_{i-1}+\sum_{j\le i-2}\rho^{\gamma(i-2-j)}G_j\right).
\]
The first two steps obey the same formula with empty sums.  The geometric
sequence has bounded $\ell^1$ norm.  Its convolution therefore has
$\ell^2$ norm at most a constant times that of $(G_j)$, which, together
with \eqref{eq:Gsum}, proves \eqref{eq:deltasum}.
\end{proof}

\begin{proposition}\label{prop:tail}
For $1\le r\le R$ the stopped process satisfies
\begin{equation}\label{eq:quartictail}
 \Prob\{\max_{i\le\text{crossing or }N}|Z_i|>r\}
 \le Ce^{-cr^4}+Ce^{-cK_*}.
\end{equation}
There is an absolute $\theta>0$ such that, if
\begin{equation}\label{eq:Phi}
 \Phi_R(t)=
 \begin{cases}
 e^{\theta t^4},&0\le t\le R,\\
 e^{\theta R^4}\bigl(1+4\theta R^3(t-R)\bigr),&t>R,
 \end{cases}
\end{equation}
then the continued, unstopped field satisfies
\begin{equation}\label{eq:moment}
 \E\int_Q\Phi_R(|Z_N(x)|)\,dx\le C.
\end{equation}
\end{proposition}
\begin{proof}
At an active step the increment has the form
\[
 \Delta_i=K_*^{-1/2}A(\widehat z_i)U_i,
\]
where $U_i$ is conditionally centered Gaussian with covariance at most
$CI$.  At inactive steps it is zero.  All terms below are zero after the
crossing.  Let $S_i=1+|Z_i|^2$, frozen after crossing, and put
$M_i=2Z_{i-1}\cdot\Delta_i$.  From \eqref{eq:Aproperties},
\[
 \E(M_i^2\mid\mathcal F_{i-1})
 \le\frac C{K_*}(1+R^2\delta_i^2),\qquad
 |\Delta_i|^2\le\frac C{K_*}(S_{i-1}+\delta_i^2)|U_i|^2.
\]
By Lemma~\ref{lem:mismatch}, the sum of the conditional variance bounds
is at most $C(1+R^4/K_*)=C$, except on the event in
\eqref{eq:Gsum}.  Conditional Gaussian exponential martingales imply
\begin{equation}\label{eq:marttail}
 \Prob\left\{\max_\ell\left|\sum_{i\le\ell}M_i\right|>u\right\}
 \le Ce^{-cu^2}+Ce^{-cK_*}.
\end{equation}
Here the exponential martingale is stopped when its predictable variance
exceeds the fixed bound.  Thus this argument restricts an event; it does
not condition on the future event \eqref{eq:Gsum}.

The conditional Gaussian-square formula also gives
\[
 \Prob\{\sum_i|U_i|^2>C K_*\}\le Ce^{-cK_*}.
\]
Furthermore, for $u\ge1$,
\begin{equation}\label{eq:weighted}
 \Prob\left\{\sum_i\delta_i^2|U_i|^2/K_*>u,
                  \ \sum_i\delta_i^2\le C R^2\right\}
 \le C\exp(-cK_*u/R^2).
\end{equation}
To verify this, $\delta_i$ is predictable and at most $2R$.  For a small
fixed $c$, the conditional logarithm of the moment generating function
of $(c/R^2)\delta_i^2|U_i|^2$ is at most
$C\delta_i^2/R^2$.  Iteration gives a compensated exponential bound;
restrict its compensator to $\sum_i\delta_i^2\le C R^2$ and apply
Markov's inequality.  This proves \eqref{eq:weighted} without conditioning
on that future restriction.

The exact identity
$S_i-S_{i-1}=M_i+|\Delta_i|^2$ and discrete Gronwall give, on
$\sum_i|U_i|^2\le CK_*$,
\[
 \max_i S_i\le C\left(1+max_\ell\left|\sum_{i\le\ell}M_i\right|
                    +\sum_i\delta_i^2|U_i|^2/K_*\right).
\]
Indeed the remaining nonnegative coefficient of $S_{i-1}$ sums to a
constant and the resulting Gronwall factor is its exponential.  Use
\eqref{eq:marttail} at $u\asymp r^2$ and \eqref{eq:weighted} at the
same threshold.  Since $K_*/R^2=R^2\ge r^2$, this proves
\eqref{eq:quartictail}, with enlarged constants for bounded $r$.
In particular the crossing probability is at most $Ce^{-cK_*}$.

For the continued field, conditional orthogonality of increments and
\eqref{eq:rowbound} give $\E|Z_N|^2\le C R^2$.
The function \eqref{eq:Phi} is positive, nondecreasing and convex.
On no crossing, integrate \eqref{eq:quartictail} up to $R$, with
$\theta$ smaller than the tail constant, to bound its expectation.
On crossing use the global bound
\[
 \Phi_R(t)\le e^{\theta R^4}(1+4\theta R^3t).
\]
Cauchy--Schwarz bounds its contribution by
$Ce^{(\theta-c/2)K_*}(1+R^4)$.  Reduce $\theta$ again.  This is bounded,
and averaging over the independent uniform $x$ proves
\eqref{eq:moment}.
\end{proof}

\section{Smoothing and completion of the Gaussian source}

Let $G$ be the mean-zero Green function of $\Delta$ on $T$, so that
$\Delta G=\delta_0-1/4$, and put $L_h=\nabla G*\eta_h$.
For $x,z\in Q$ set
\begin{equation}\label{eq:F}
 F_h(x,z)=\sum_{g\in\{\pm1\}^2}L_h(x-gz).
\end{equation}
It has zero mean in $z$, zero $x$-normal component, and
$\diver_xF_h(x,z)=k_h(x,z)-1$.

\begin{lemma}\label{lem:green}
For all $x\in Q$,
\begin{align}
 \|F_h(x,\cdot)\|_\infty&\le C/h,&
 \|F_h(x,\cdot)\|_2^2&\le C\log(2/h),\label{eq:greenbasic}\\
 \|\nabla_zF_h(x,\cdot)\|_2^2&\le C/h^2,&
 \|D_x^jF_h\|_\infty&\le C_jh^{-1-j}\quad(0\le j\le3).
 \label{eq:greenderiv}
\end{align}
If $P$ is projection onto constants of any convex partition with cell
diameters at most $h$, then
\begin{equation}\label{eq:resvar}
 \|(I-P)F_h(x,\cdot)\|_2^2\le C.
\end{equation}
\end{lemma}
\begin{proof}
Cut off $(2\pi)^{-1}\log|w|$ near zero in $T$.  Its Laplacian is
$\delta_0$ plus a smooth function; subtract the required mean, and solve
the smooth remainder by Fourier series.  This constructs $G$ and gives
$|\nabla G(w)|\le C(1+\dist_T(w,0)^{-1})$ and, away from zero,
$|D^j\nabla G(w)|\le C_j(1+\dist_T(w,0)^{-1-j})$.
For the smoothed kernel split the convolution into distances $O(h)$ and
its complement.  On the former move derivatives to the bump; integration
of $|w|^{-1}$ on a radius-$Ch$ disk is $O(h)$.  On the latter use the
unsmoothed derivatives.  Thus
\[
 |L_h(w)|\le\frac C{h+\dist_T(w,0)},\qquad
 |\nabla L_h(w)|\le\frac C{(h+\dist_T(w,0))^2},
\]
and the indicated derivative supremum bounds follow in the same way.
Integration in dimension two proves \eqref{eq:greenbasic}--\eqref{eq:greenderiv},
with the fixed reflection sum included.

For $z,z'$ in one cell, $|z-z'|\le h$.  Along their segment the
denominator $h+\dist_T(x-gz,0)$ changes by at most a constant factor.
Consequently
\[
 |L_h(x-gz)-L_h(x-gz')|
 \le\frac{Ch}{(h+\dist_T(x-gz,0))^2}.
\]
Average over $z'$ in that cell, square, and integrate in $z$.  Summing
over cells and reflections gives a bound by a constant times
$\int_T h^2(h+\dist_T(w,0))^{-4}\,dw$, which is bounded.  This is
\eqref{eq:resvar}.
\end{proof}

\begin{proposition}\label{prop:gaussian}
Given a fixed $\eps_0>0$, for all sufficiently small $h$ there is a joint
law of mean-zero white noise $\xi$ and a smooth zero-normal field $V_h$
such that
\begin{equation}\label{eq:gaussianflux}
 \diver V_h=\xi(k_h(x,\cdot)-1),\qquad
 \int_Q\Phi_R\left(\frac{|V_h|}{C\sqrt{K_*}}\right)\le C
\end{equation}
with probability at least $1-\eps_0$.  Here $K_*,R$ are as in
\eqref{eq:KR}, and $C$ may depend on $\eps_0$.
\end{proposition}
\begin{proof}
Reflect $Z_N$ as a vector and convolve by $\eta_h$.  The distributional
zero-normal identity makes reflection and convolution commute with
divergence.  Jensen and \eqref{eq:moment} retain the bounded expected
$\Phi_R$ integral.  Its source, before normalization by $\sqrt{K_*}$,
is the smoothing of $\xi-\xi_{\rm res}$.

Add the residual field
\[
 E_h(x)=W_{N+1}((I-P_N)F_h(x,\cdot)).
\]
All final cells have diameter at most $h$, so \eqref{eq:resvar} bounds
its conditional pointwise variance by $C$.  By the derivative estimates,
its conditional expected squared $H^3(Q)$ norm is $O(h^{-8})$, uniformly
in the random partition.  The Sobolev embedding
$H^3(Q)\hookrightarrow C^1(Q)$ and Markov's inequality imply, for
example, a $C^1$ norm at most $h^{-6}$ except with probability $O(h^4)$.
On an $h^8$-mesh, the Gaussian union bound then gives
\[
 \|E_h\|_\infty\le C\sqrt{K_*}
\]
with probability $1-o(1)$; interpolation contributes at most $h^2$.
Higher Sobolev orders give smooth versions.  The divergence is exactly
the missing residual source and its normal component is zero.

Adding a bounded normalized error preserves the estimate after a fixed
rescaling: if $\|E\|_\infty\le B$, convexity gives
\[
 \Phi_R(|J+E|/2)\le\tfrac12\Phi_R(|J|)+\tfrac12\Phi_R(B).
\]
For fixed $B$, the last term is uniformly bounded.  Apply this observation
and Markov's inequality to the expected integral, with failure budget
$\eps_0$, to prove the proposition.
\end{proof}

\section{The empirical--Gaussian coupling}

We record all details of the transfer because the source must remain
exact, and the two empirical samples must retain their independent
product law.  The only non-elementary probabilistic input is the
following local coupling: for every $\lambda\ge1$ there is a coupling of
$N_\lambda\sim\operatorname{Pois}(\lambda)$ and $Z\sim N(0,1)$ such that
\begin{equation}\label{eq:poissoncoupling}
 \Prob\{|N_\lambda-\lambda-\sqrt\lambda Z|>t\}\le Ce^{-ct}
 \qquad(t\ge1).
\end{equation}
This is \cite[Lemma 4.5]{LachiezeMuirhead}.  The error has mean zero,
since both marginals have their stated means.

\begin{lemma}\label{lem:coupling}
For any fixed $\eps_0>0$, $h$ chosen by \eqref{eq:mesh}, and sufficiently
large $n$, one can jointly realize independent uniform samples $X,Y$,
mean-zero white noise $\xi$, and a smooth zero-normal error field $E_n$
so that
\begin{equation}\label{eq:empiricalcoupling}
 \rho_{X,h}-\rho_{Y,h}
 =\sqrt{2/n}\,\xi(k_h(x,\cdot)-1)+\diver E_n,
 \qquad \|E_n\|_\infty\le C a_n
\end{equation}
with probability at least $1-\eps_0$.
\end{lemma}
\begin{proof}
First treat one uniform sample $U$.  Let $P_h$ be projection onto the
constants of the regular $h$-grid, and define
$b_C(x)=h^{-2}\int_C F_h(x,z)\,dz$.  Lemma~\ref{lem:green} gives
\begin{gather*}
 \sum_C b_C(x)=0,\quad \max_C|b_C(x)|\le C/h,\quad
 \sum_C|b_C(x)|^2\le Ch^{-2}\log(2/h),\\
 \Lip_x b_C\le C/h^2,\qquad
 \|(I-P_h)F_h(x,\cdot)\|_2^2\le C.
\end{gather*}
We compare successive fluxes; applying $\diver$ to each always gives the
corresponding exact difference of smoothed mean-zero sources.

Replace $F_h(x,U_i)$ by $b_{C(U_i)}(x)$.  The differences are independent,
centered, bounded by $C/h$, and have variance at most $C$.  Scalar
Bernstein inequalities in the two coordinates give at threshold $Da_n$
for the normalized sum the exponent
\[
 \frac{cD^2\log n}{1+D/A}.
\]
A union bound over a mesh of size $n^{-8}$ succeeds for sufficiently
large fixed $D$.  The normalized fields have deterministic Lipschitz
bound $C/h^2$, so interpolation is negligible.

Now take $P\sim\operatorname{Pois}(n)$ independent of an infinite iid
sequence extending $U$, and replace the first $n$ points by the first
$P$ points, still dividing by $n$.  On $|P-n|\le B\sqrt n$ the difference
is a sum of at most $B\sqrt n$ independent centered $b_C$ variables,
conditionally on $P$.  The probability of the complementary size event
is at most $B^{-2}$.  Bernstein's exponent at $Da_n$ is at least
\[
 c\min\{D^2\sqrt n/B,\ Dn a_n h\}
 \ge c\min\{D^2\sqrt n/B,\ DA\log n\}.
\]
Choose $B$ for the desired failure budget and then $D$ for the same mesh
argument.  Subtracting the constant mode for every point means that a
change of sample size creates no unaccounted constant source.

The Poisson cell counts $N_C$ are independent with common mean
$\lambda=nh^2$.  Couple them independently to standard Gaussians $Z_C$
using \eqref{eq:poissoncoupling}, conditionally on the already sampled
counts.  The errors
$E_C=N_C-\lambda-\sqrt\lambda Z_C$ are independent centered variables
with uniform exponential tails.  The error flux is
$n^{-1}\sum_C E_Cb_C$.  Weighted Bernstein gives exponent at least
\[
 c\min\left\{\frac{D^2 n^2a_n^2h^2}{\log(2/h)},\ Dn a_nh\right\}
 \ge c'\min\{D^2A^2,DA\}\log n.
\]
Also $\max_C|E_C|\le C\log n$ with probability $1-o(1)$.  On this event
the flux Lipschitz bound is $O(h^{-2})$, because
$h^{-2}\log n/n=O(1)$.  A mesh argument again bounds this error uniformly
by $Ca_n$.

Realize $Z_C$ as $W_Q(\ind_C/h)$, and fill the orthogonal complement by
independent white noise.  Then
\[
 \frac{\sqrt\lambda}{n}\sum_C Z_C b_C(x)
 =\frac1{\sqrt n}W_Q(P_hF_h(x,\cdot)).
\]
The omitted Gaussian field
$n^{-1/2}W_Q((I-P_h)F_h(x,\cdot))$ has variance at most $C/n$.
Its expected squared $H^3$ norm is $O(n^{-1}h^{-8})$.  The same Sobolev,
net and interpolation argument as above bounds its supremum by $Ca_n$
with probability $1-o(1)$.  For example its Lipschitz norm is at most
$n^5$ with probability $1-o(1)$, and the $n^{-8}$ mesh suffices.

Combining these four differences proves the one-sample assertion.  Use
independent copies of the entire construction for $X$ and $Y$.  They
retain their required product law, and
$\xi=(W_X-W_Y)/\sqrt2$ is standard white noise; constants are irrelevant
when paired with $k_h(x,\cdot)-1$.  Summing the smooth zero-normal errors
proves \eqref{eq:empiricalcoupling}.
\end{proof}

\section{A bounded comparison field and the quartic splice}

The classical Leighton--Shor theorem supplies, with probability $1-o(1)$,
a matching from either sample to the same evenly spread $n$-point set
whose largest edge has length at most
$C(\log n)^{3/4}/\sqrt n$.  Compose the two matchings.  Thus, writing
$K_*=\log(2/h)$ and $R=K_*^{1/4}$ as before, one obtains a matching of
$X$ to $Y$ of maximum length at most $C a_nR$.  The stronger classical
failure estimate is $C\exp(-c(\log n)^{3/2})$
\cite[Theorem 4.7.1]{TalagrandBook}.

\begin{lemma}\label{lem:bounded}
On the count event of Lemma~\ref{lem:density} and this bottleneck event,
there is a smooth vector-reflection-invariant field $B$ such that
\begin{equation}\label{eq:B}
 \diver B=\rho_{X,h}-\rho_{Y,h},\qquad
 \|B\|_\infty\le C a_nR.
\end{equation}
\end{lemma}
\begin{proof}
Let $s_*=C a_nR$ bound the lengths in the classical matching.  First
convolve its straight paths at radius $s_*$ on the reflected torus.  The
field is
\[
 B_{s_*}(x)=\frac1n\sum_i\sum_g\int_0^1
 g(Y_{\pi(i)}-X_i)
 \eta_{s_*}\bigl(x-g((1-t)X_i+tY_{\pi(i)})\bigr)\,dt.
\]
Differentiation in $t$ gives divergence
$\rho_{X,s_*}-\rho_{Y,s_*}$.  A contributing path starts within
$Cs_*$ of $x$.  The count bound implies that at most $Cns_*^2$ starting
points contribute.  Each velocity is at most $s_*$ and each kernel at
most $Cs_*^{-2}$, so $\|B_{s_*}\|_\infty\le Cs_*$.

For each marginal repair the smoothing radius from $s_*$ to $h$ by the
dilation paths $gX_i+s(t)w$, where $w$ has density $\eta$ and $s(t)$
runs linearly between the two radii.  Their time densities are the
corresponding reflected smoothings, uniformly bounded by
Lemma~\ref{lem:density}, and their speeds are $O(s_*)$.  Their integrated
fluxes are bounded by $Cs_*$ and have exactly the divergence of the
endpoint density difference.  Choose the orientations and subtract the
$Y$ repair to obtain \eqref{eq:B}.  All fields have the required vector
reflection symmetry and hence zero normal component on $Q$.
\end{proof}

\begin{lemma}[Divergence-preserving splice]\label{lem:splice}
Let $R\ge1$.  Suppose smooth vector-reflection-invariant fields $J,B$ on
$T$ have the same divergence and
\[
 \int_Q\Phi_R(|J|)\le D,\qquad \|B\|_\infty\le C_B R.
\]
Then a smooth vector-reflection-invariant field $J_*$ with that divergence
satisfies
\begin{equation}\label{eq:spliced}
 \int_Q e^{c_*|J_*|^4}\le C_*,
\end{equation}
where $c_*>0,C_*<\infty$ depend only on $D,C_B,\theta$.
\end{lemma}
\begin{proof}
Let $M$ be the centered Hardy--Littlewood maximal operator on $T$, and
set $E=\{M|J|\le\lambda\}$, where $\lambda=C_2R\ge R$ and $C_2$ is
fixed.  Since $J-B$ is divergence-free and has zero mean by vector
reflection, its nonzero Fourier coefficients give a periodic smooth
stream function $u$ with $J-B=\nabla^\perp u$ and mean zero.

We recall the pointwise Sobolev estimate
\[
 |u(x)-u(y)|\le C\dist_T(x,y)
       \bigl(M|\nabla u|(x)+M|\nabla u|(y)\bigr).
\]
To prove it, telescope the averages over balls of radii
$2^{-j}\dist_T(x,y)$ about each point, using the $L^1$ Poincar\'e
inequality, and compare the two largest balls in a ball of three times
the radius.  Poincar\'e on a ball follows by integration on segments,
and the same argument in finitely many charts treats large torus
distances.  On $E$, $M|\nabla u|\le\lambda+C_BR$, so $u|_E$ is
$CR$-Lipschitz.  The McShane formula
$v(x)=\inf_{y\in E}(u(y)+CR\dist_T(x,y))$ extends it with the same
Lipschitz constant.  If $E$ is empty take $v=0$.

The mean-zero stream function has the determinant reflection symmetry
$u(gx)=\det(g)u(x)$.  Averaging $v$ with these signs retains its Lipschitz
constant and agreement with $u$ on the invariant set $E$.
Consequently $K=B+\nabla^\perp v$ has the desired divergence,
$\|K\|_\infty\le CR$, and $K=J$ almost everywhere on $E$.
For the last statement use locality of weak derivatives on the set where
two Lipschitz functions agree; it follows, for instance, by applying the
one-dimensional absolute-continuity property on almost every parallel
line and then to both coordinate derivatives.

Convexity implies $\Phi_R(M|J|)\le M(\Phi_R(|J|))$.
The weak $(1,1)$ maximal inequality gives
\begin{equation}\label{eq:badset}
 |E^c|\le C D/\Phi_R(\lambda)\le C D e^{-\theta R^4}.
\end{equation}
Here weak type follows from the disjoint-ball covering argument: choose
balls whose averages exceed the threshold, select disjoint ones by
decreasing radius, and cover the original set by their fixed dilates.
For $x\in E$ with $|J|\le R$, a sufficiently small $c_*$ bounds
$e^{c_*|J|^4}$ by $\Phi_R(|J|)$.  The part with $R<|J|\le\lambda$ has
measure at most $D e^{-\theta R^4}$, and its exponential is at most
$e^{c_*C_2^4R^4}$.  On $E^c$ use \eqref{eq:badset} and
$|K|\le CR$.  Choosing $c_*$ below both relevant constant multiples of
$\theta$ bounds $\int_Qe^{c_*|K|^4}$.

Finally mollify $v$ with an arbitrarily narrow even torus kernel.  The
resulting field equals $K*\eta_\delta+B-B*\eta_\delta$.  Its divergence
is still $\diver B$, and the last term can have supremum at most one.
Jensen and a further fixed reduction of $c_*$ preserve the bound.  This
proves \eqref{eq:spliced} with a smooth field.
\end{proof}

\section{Proof of the theorem and the indexing convention}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the mesh \eqref{eq:mesh}.  Choose a small fixed failure budget
$\eps_0$, for example $1/20$.  The white-noise marginal in
Proposition~\ref{prop:gaussian} agrees exactly with the white-noise
marginal in Lemma~\ref{lem:coupling}.  Join their two joint laws by
conditioning on this common marginal.  This is legitimate on countable
isonormal coordinates; the fields are also determined by countably many
coordinates.  Equivalently, regular conditional probabilities on these
standard Borel spaces give the usual gluing of probability laws.

Since $\sqrt{K_*/n}\asymp a_n$, the field
$J=\sqrt{2/n}\,V_h+E_n$ has exact divergence
$\rho_{X,h}-\rho_{Y,h}$ and obeys
\[
 \int_Q\Phi_R\bigl(|J|/(C a_n)\bigr)\le C
\]
except on an event of probability at most $2\eps_0+o(1)$.
The bounded normalized error is absorbed by convexity as in the proof
of Proposition~\ref{prop:gaussian}.  The count and classical bottleneck
events have probability $1-o(1)$.  On their intersection,
Lemma~\ref{lem:bounded} supplies a same-divergence comparison field.
Apply Lemma~\ref{lem:splice} in units of $C a_n$ to obtain a smooth
zero-normal field with
\[
 \int_Q\exp\left((|J_*|/(C'a_n))^4\right)\le C''.
\]
The density bounds and Lemma~\ref{lem:transport} now give a single
permutation satisfying \eqref{eq:main}.  The intersection probability is
larger than $1/2$ for all sufficiently large $n$.  For the finitely many
remaining $n\ge2$, increase $L$ so that the deterministic bound
$|X_i-Y_k|\le\sqrt2$ makes every summand at most two.  Finally
$|X_i^j-Y_{\pi(i)}^j|\le|X_i-Y_{\pi(i)}|$ proves
\eqref{eq:coordinate} for both coordinates of the same permutation.
\end{proof}

\begin{corollary}\label{cor:indexing}
There is an absolute $L'>0$ such that, for each $N\ge2$ and independent
uniform samples $(X_i)_{i=0}^N,(Y_i)_{i=0}^N$, with probability at least
$1/2$ a permutation of $\{0,\ldots,N\}$ satisfies
\[
 \sum_{i=0}^N\exp\left(\left(\sqrt{\frac N{\log N}}
             \frac{|X_i^j-Y_{\pi(i)}^j|}{L'}\right)^4\right)\le2N,
 \qquad j=1,2.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} with $n=N+1$.  Multiply the displacement
scale by $4^{1/4}$.  Concavity of $t\mapsto t^{1/4}$ bounds the new
exponential average by $2^{1/4}<4/3$.  Its sum is therefore at most
$(4/3)(N+1)\le2N$.  The scales
$\sqrt{\log(N+1)/(N+1)}$ and $\sqrt{\log N/N}$ are comparable by
absolute constants for $N\ge2$.  Increasing $L'$ absorbs this comparison.
This also covers the literal indexing of \cite{TalagrandMatching}.
\end{proof}

\end{document}